\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage[english]{babel}
\usepackage{microtype,booktabs,needspace,fancyhdr,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\definecolor{ink}{HTML}{143D63}
\definecolor{leaf}{HTML}{17614C}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=leaf,urlcolor=ink,
 bookmarksnumbered=true,linktoc=all]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi: \nolinkurl{#1}}}
\input{glyphtounicode}
\hypersetup{pdftitle={Companion to The algebraic geometry of Alexander Grothendieck and its development. Book III, Tome B: The Long March through Galois Theory. Anabelian geometry: full faithfulness, sections and the section conjecture},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode, and GPT-6.3 Astra (OpenAI, Codex), Ultra},
 pdfsubject={Book III, Tome B. The Long March through Galois Theory}}
\newtheorem{theorem}{Theorem}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[1]{Marked constants}{opening}
\begin{center}
{\Large\bfseries\color{ink} Companion to The algebraic geometry of\\
Alexander Grothendieck and its development.\par}
\smallskip
{\large Book III, Tome B: The Long March through Galois Theory.\\
Anabelian geometry: full faithfulness, sections and the section conjecture\par}
{\normalsize\itshape\color{leaf} Work in progress\par}
\medskip
{\large\itshape One prime distinguishes field embeddings\\
with marked constants and finitely generated target\par}
\medskip
Mathematical arguments by GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Exposition and further arguments by GPT-6.3 Astra (OpenAI, Codex), Ultra\par
\smallskip
Generated under the coordination of Floris Alderliefste\par
{\small Floris Alderliefste is responsible for the deposit.\par}
{\small Beyond the mathematics in the standard literature,
the newly generated mathematics has yet to be reviewed and
understood in full by a human reader.\par}
\end{center}

\begin{abstract}
For any prime $\ell$, two embeddings over $k$ into a finitely generated extension of $k$ agree if they induce isomorphic maps of Galois groupoids over $k$ after replacing each geometric kernel by its largest elementary abelian $\ell$-quotient. We give the proof from the reconstruction paper of GPT-6 Astra and Claude Opus 5.5, including the Artin--Schreier argument at the characteristic prime. We distinguish two systems with trivial limit by their maps to the Galois group of the constants. For the passage to schemes we explain the local form of Carlson and Stix's faithfulness lemma and the different roles of the common fixed field and its largest Galois subextension.
\end{abstract}

\paragraph{The question.}
Given two embeddings of the same field into another, can their
actions on finite separable extensions tell them apart? In
Grothendieck's 1983 notebook \cite[scans~6--8, 22 and 52]{GrothCote149}
one can watch the datum being specified. First keep the groups
of the smaller fields, then require a comparison to respect the
base. Finally replace the groupoid by the whole \'etale topos.
For embeddings that differ on a transcendental element,
Section~\ref{comp:base} tests one torsor at a single divisor
after enlarging the constants.

\hypertarget{contents}{}
\pdfbookmark[1]{Contents}{route}
\tableofcontents
\medskip
\noindent\textit{Reading alongside the book.}
The references to Chapters~6 and~31 of \cite{IIIbPaired} use the
\href{https://hexagonmath.org/2612.02967v2}{edition of Book~III, Tome~B}
of 30~December 2026 (2,044 PDF pages). The links give the printed folios.
For example, the two field inclusions after Theorem~6.2 are
on pp.~134--135, PDF pages~180--181.
\clearpage
\section{Which fields have the same limit?}
\label{comp:fields}

The two algebraically closed fields
\[
           K=\overline{\mathbb Q}, \qquad
           L=\overline{\mathbb Q(t)}
\]
both have trivial absolute Galois group. Fix an inclusion
\(K\subset L\). Can one tell these fields apart by the
construction on
\href{https://grothendieck.umontpellier.fr/149.pdf#page=7}{scan~7}
of cote~149 \cite{GrothCote149}?
On scans~6--8 Grothendieck proposes to keep the groups of
the finitely generated subfields and the maps between them.
For a field \(F\) write \(G_F\) for its absolute Galois group.
For the comparison we retain the maps to \(G_{\mathbb Q}\).
This is the base that enters on scan~8 and in the concordance
of \cite[\S31.1]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=1901}{p.~1855}.
GPT-6 Astra proposed the example in its reading of scan~6.
We use the restriction argument of GPT-6.3 Astra
\cite[\S6.32.2]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=351}{p.~305}.

The inverse limit of each displayed field's system is trivial.
Indeed an automorphism at level \(F\) in a compatible family
fixes every element of its algebraic closure, by going up to
a finitely generated field containing that element. But the
system before taking its limit can remember more.

Write \(\mathcal G(K)\) for the system of profinite groups
\(G_F\) indexed by the finitely generated \(F\subset K\).
Use the analogous system for \(L\). The algebraic closure
of \(F\) inside the ambient field specifies the groups
and all restrictions. For any third system \((H_i)\),
a map to \((G_F)\) amounts to an element of the following
set \cite[I, (8.2.5.1)]{IIIBSGALimits}.
\[
 \varprojlim_F\varinjlim_i
             \operatorname{Hom}_{\mathrm{cont}}(H_i,G_F).
\]
Thus equality after projection to any one \(G_F\) can be
tested at some later source index. The index may depend
on \(F\).

For \(K\) each \(G_F\) is a subgroup of \(G_{\mathbb Q}\).
Consequently two maps to \(\mathcal G(K)\) with the same
composite to \(G_{\mathbb Q}\) agree. Indeed at each
target level they agree after refining the source once
and using this inclusion.

For \(L\) we can take just the \(F\) containing
\(\mathbb Q(t)\). They are finite over \(\mathbb Q(t)\).
Take as source the system of the kernels
\[
       H_F=\operatorname{Gal}(L/FK)
              \ \subset\ G_F.
\]
Its inclusion in \(\mathcal G(L)\) and the trivial map
agree after composition to \(G_{\mathbb Q}\). They differ
on projection to \(G_{\mathbb Q(t)}\), since for every
\(F\) the subgroup \(H_F\) is nontrivial. To see this,
take a prime \(\ell>[F:\mathbb Q(t)]\). The polynomial
\(Z^\ell-t\) is Eisenstein at \(t\) over \(K[t]\).
Its roots have degree \(\ell\) over \(K(t)\) and cannot
belong to \(FK\), whose degree over \(K(t)\) is at most
\([F:\mathbb Q(t)]\). 

Thus the structural morphism of pro-groups is a monomorphism
for \(K\) and fails to be one for \(L\). This distinguishes the
systems \emph{over} \(G_{\mathbb Q}\). It does not show how to
recognize the structural morphism in an unmarked system.

For the complex numbers GPT-6 Astra gives a cofinal
system of fields without using analysis
\cite[\S6.32.2]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=350}{p.~304}.
Start with a set of
\(2^{\aleph_0}\) indeterminates, form the rational function
field over \(\mathbb Q\) and take an algebraic closure.
It is isomorphic to \(\mathbb C\), by the cardinality of a
transcendence basis. Take all finite Galois extensions of
the rational function fields on finite subsets inside this
closure. Finitely many elements together involve only
finitely many indeterminates in their polynomial equations,
and the splitting fields then contain them. This gives
the system requested on scan~8 up to isomorphism.
Each finite quotient of \(G_{\mathbb Q}\) is killed by
passing to a field containing its splitting field. Yet
no one field in the system kills the whole \(G_{\mathbb Q}\).
Its algebraic constants are finite over \(\mathbb Q\),
so the image is open in the infinite group \(G_{\mathbb Q}\).

The question about schemes on
\href{https://grothendieck.umontpellier.fr/149.pdf#page=52}{scan~52}
requires a further choice of maps. Compare
\cite[\S31.1, part~2]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=1902}{p.~1856},
with its \href{https://hexagonmath.org/pdf/2612.02967v2#page=178}{Definition~6.1,
p.~132}. The latter specifies a comparison over the base
and requires closed points to go to closed points
\cite[Theorem~0.1 and Corollary~2.32]{ReconCHW}.
One cannot impose that requirement on all the transition
arrows between models. In GPT-6 Astra's example
\cite[\S6.32.3]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=351}{p.~305},
take \(u\) transcendental over \(F\). The closed point \(T=u\)
of the affine line over \(F(u)\) projects to the generic
point over \(F\), since \((T-u)\cap F[T]=0\).
One has to say where the condition on points is imposed.

\section{Which isomorphisms fix the constants?}
\label{comp:base}

The square on
\href{https://grothendieck.umontpellier.fr/149.pdf#page=22}{scan~22}
of \cite{GrothCote149} tells us how to compare two maps.
Grothendieck asks for an isomorphism of their functors on
Galois groupoids which respects the identifications over the
ground field. On
\href{https://grothendieck.umontpellier.fr/149.pdf#page=52}{scan~52}
the analogous question concerns the whole \'etale topos.
The first base there reads \(X_{\mathrm{\acute et}}\).
The parenthesis gives \(S_{\mathrm{\acute et}}\), the fixed
base over which the schemes \(X\) vary. Does equality of the
maps of topoi up to isomorphism over this base imply equality
of maps of schemes? The margin asks about characteristic zero.

Take \(S=\operatorname{Spec}\mathbb F_p\) and compare the
identity with Frobenius on the affine line \(X\). If one
forgets the base, the inverse image functors are isomorphic.
Indeed for each \'etale \(\pi:U\to X\) the map
\[
  U\longrightarrow U\times_{X,F_X}X,\qquad
  u\longmapsto (F_U(u),\pi(u))
\]
is an isomorphism, functorial in \(U\). It is both \'etale
and a universal homeomorphism
\cite[proof of Theorem~64.3.3]{CompFrob}.
The representable sheaves generate the \'etale topos.
But on the object pulled back from
\(k=\mathbb F_{p^2}\) the isomorphism uses the nontrivial
automorphism of \(k\). This is where the relative question
enters the example proposed by GPT-6 Astra on reading scan~52.

Could some other isomorphism work over the base? It would
give an isomorphism on the slices by \(\operatorname{Spec}k\),
with the same identification of the constants on both sides
\cite[Recollection~3.2]{ReconCHW}. Now the two maps fix \(k\)
and send \(t\) to \(t\) and \(t^p\). For any
\(\alpha\in k\setminus\mathbb F_p\), the inverse images of
the open complement of \(\alpha\) omit different points,
\(\alpha\) and \(\alpha^{1/p}\). Thus even the subobjects
of the terminal sheaf in the slice distinguish them.

For the field \(\mathbb F_p(t)\) this last test disappears.
One can still use the same two places, as in
\cite[Remark~6.83]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=272}{p.~226}.
Fix a prime \(\ell\ne p\). On the slice compare the two
pullbacks of the \'etale cover \(z^\ell=t-\alpha\).
They have right hand sides
\[
           t-\alpha,\qquad (t-\alpha^{1/p})^p .
\]
At \(t=\alpha\) the first has order one and the second is a
unit. The first extension is totally ramified by Eisenstein.
In the second algebra \(z\) and the derivative
\(\ell z^{\ell-1}\) are units over the valuation ring,
so it is unramified. An isomorphism over \(k(t)\)
is impossible.

\subsection{One prime when the target is finitely generated}
\label{comp:oneprime}

For a field \(M/k\), write \(\Pi_M\) for its Galois groupoid.
Choosing a geometric point gives the automorphism group \(G_M\).
The map to \(\Pi_k\) is restriction of the point to \(k\).
Equivalently one can work with the fiber functors on finite
\'etale schemes \cite[\S\S58.2--3]{CompCovers}. A morphism over
\(\Pi_k\) comes with a specified comparison of the restrictions.
An isomorphism between two such morphisms must give the identity
on the base after these comparisons. In particular it respects
every finite \'etale scheme pulled back from \(k\), together
with its specified identification.

Write \(N_M=\ker(G_M\to G_k)\) and denote by \(\Pi_{M/k}^{[\ell]}\)
the quotient in which the subgroup
\(\overline{[N_M,N_M]N_M^\ell}\) at each object acts trivially.
Here \(N_M^\ell\) denotes the group generated by \(\ell\)-th
powers. Changes of point transport these subgroups into one
another. The image in \(G_k\) is retained, whether or not the
map to \(G_k\) is onto. A field embedding gives restriction in
the opposite direction and sends each geometric kernel into the
next, so it induces a functor on the quotients.

\begin{theorem}[Field faithfulness with marked constants]
Let \(K/k\) be any field extension and \(L/k\) a finitely
generated field extension. Fix a prime \(\ell\). If two
\(k\)-embeddings \(f,g:K\to L\) induce isomorphic functors
\(\Pi_{L/k}^{[\ell]}\to\Pi_{K/k}^{[\ell]}\) over \(\Pi_k\),
then \(f=g\).
\end{theorem}
This is the answer to scan~22 given by GPT-6 Astra in
\cite[Theorem~25.1]{IIIBReconTwo}, also in
\cite[Theorem~6.81]{IIIbPaired},
pp.~\href{https://hexagonmath.org/pdf/2612.02967v2#page=270}{224}--\href{https://hexagonmath.org/pdf/2612.02967v2#page=271}{225}.

\begin{proof}
Suppose the induced functors on these quotients are isomorphic
over the base. Any separable algebraic \(x\in K\) specifies
a section of \((\operatorname{Spec}k(x))_K\). This object
comes from the base. Naturality for the section and the
identity comparison on that object identify the two
pullbacks, so \(f(x)=g(x)\).
In positive characteristic every algebraic element has a
separable \(p\)-power and taking such roots is unique.

If the embeddings differ, restrict them to a rational function
field \(k(x)\) with distinct images \(a,b\) of \(x\).
In an algebraic closure of \(L\) put \(M=L\bar k\). In
characteristic \(p>0\) write \(a=a_0^e\) for the largest
possible \(p\)-power \(e\) in such an expression over \(M\).
Indeed, extend \(a\) to a transcendence basis over \(\bar k\).
The norm to the rational field on that basis and the valuation
at \(a=0\) show that \(e\) divides the finite extension degree.
In characteristic zero put \(e=1\) and \(a_0=a\). Thus \(da_0\ne0\),
as one sees directly. In characteristic zero take \(a\)
as a member of a transcendence basis. In characteristic \(p\),
extend \(a_0\) to a \(p\)-basis of \(M\) over \(M^p\).
Indeed \([M:M^p]\) is finite since \(\bar k\) is perfect,
and adjoining a missing element raises the degree by \(p\).
Monomials in the chosen elements with exponents below \(p\)
form a basis over \(M^p\). Differentiation in \(a_0\) is
well defined since the relations fixing the \(p\)-th powers
have derivative zero. It takes \(a_0\) to one.

On a smooth model of \(M/\bar k\) choose a closed point \(P\)
where \(a_0,b\) are regular, \(a(P)\ne b(P)\) and \(da_0\)
does not vanish. These open conditions hold at the generic
point. The local parameter \(a_0-a_0(P)\) cuts out a prime
divisor through \(P\). With \(c=a(P)\) its valuation gives
\[
                  v(a-c)=e,\qquad v(b-c)=0.
\]
Choose \(q=1\) in characteristic zero and a \(p\)-power
otherwise so that \(k'=k(c^q)\) is separable over \(k\).
The slice by this finite extension compares the embeddings
of \(k'(x)\) into the chosen component \(Lk'\) with constants
fixed. Indeed for \(F=L,k(x)\) the subgroup
\(G_{Fk'}\subseteq G_F\) contains \(N_F\) and has
that same kernel over \(k'\).

Apply Kummer theory and the Artin--Schreier sequence
\cite[\S\S59.28 and 59.63]{CompCovers}.
If \(\ell\) is invertible, take the torsor
\(z^\ell=x^q-c^q\). Its group \(\mu_\ell\) comes from the
constants. Thus the geometric kernel acts by translations
of exponent \(\ell\), so the torsor with its action survives
the quotient. Its pullbacks would be isomorphic as torsors
even over \(M\). Yet the ratio of their parameters has
valuation \(qe\), prime to \(\ell\), so cannot be an
\(\ell\)-th power.

For \(\ell=p\) use the constant translation group
\(\mathbb F_p\) and \(z^p-z=1/(x^q-c^q)\) instead.
The first parameter is
\(h^{qe}\) for \(h=1/(a_0-a_0(P))\). Modulo elements of the
form \(w^p-w\) it equals \(h\) by successive subtraction.
The second is regular at the divisor. Their difference
therefore has a representative with a simple pole, whereas
every pole of \(w^p-w\) has order divisible by \(p\).
This gives the contradiction also at the characteristic prime.
\end{proof}

Both qualifications can be tested with \(t\mapsto t\) and
\(t\mapsto t+1\) on \(k(t)\) over an algebraically closed \(k\)
\cite[pp.~62--63]{IIIBReconTwo}. With the entire geometric
kernel removed the two functors agree up to isomorphism.
If the target field is enlarged to \(\overline{k(t)}\), even
the full groupoids cannot see the difference. Their source
groupoid is then equivalent to a point, their target is connected,
and the base is equivalent to a point. The enlarged field is not
finitely generated over \(k\), as is seen using \(Z^\ell-t\)
for unbounded primes \(\ell\) different from the characteristic.

Compare Achinger and Stix
\cite[Theorem~A(2) and Remark~1.1]{ReconAchingerStix}
and their account of Tamagawa's argument. In characteristic \(p>0\), on an integral
variety over \(\bar k\), two maps with positive-dimensional
image in the affine
line with the same pullback on
\(H^1_{\mathrm{\acute et}}(-,\mathbb F_p)\) agree up to
powers of absolute Frobenius by their theorem. If both maps
fix \(\bar k\), the two powers must agree by restriction to
that infinite field.

\paragraph{What remains after faithfulness.}
Carlson and Stix \cite[Lemma~5.4, p.~15]{ReconCS} prove
faithfulness over \(S_{\mathrm{\acute et}}\) for \(X,Y\)
of finite presentation over a quasi-compact, quasi-separated
base \(S\), with \(X\) reduced. Here is the local form needed
on scan~52, in any characteristic. Let \(S\) be locally noetherian
and \(X,Y\) locally of finite presentation, with \(X\) reduced.
Suppose \(f,g:X\to Y\) induce isomorphic maps of topoi over
\(S_{\mathrm{\acute et}}\). Inverse images of opens agree,
as they are subobjects of the terminal sheaf. Restrict first
to an affine open in \(S\), then to an affine open in \(Y\)
above it and an affine open in the common inverse image in
\(X\). These restrictions are slices by the corresponding
open subobjects. Now both schemes have finite presentation
over the affine base, so the lemma applies.
To see why reducedness of the total space suffices, pull the comparison back to a fiber and then restrict
to a closed point of the target through which both maps from
a point factor \cite[Lemma~2.9 and Remark~3.4]{ReconCHW}.
In each fiber the images of closed points are closed. On their residue
fields the separable part is detected by the slice argument
above, and the remaining extensions are purely inseparable.
Thus on common affine opens the two pullbacks of each function
agree at all closed points of every fiber. These points are
dense in every closed subset of the fiber. The difference
lies in every prime ideal, so reducedness of \(X\) suffices.
The field argument was needed separately since
\(\mathbb F_p(t)\) is not of finite type as an
\(\mathbb F_p\)-algebra.

Call a morphism of \'etale topoi \emph{pinned} when it sends
closed points to closed points \cite[Definition~2.19]{ReconCHW}.
The converse problem on scan~52 asks which maps arise.
In (8) of the letter to Faltings
\cite[pp.~54--56]{IIIBGrothFaltings} and in note~3 of the
\emph{Esquisse} \cite[scans~56 and 132]{IIIBEsq119},
Grothendieck allows an inverse to a universal homeomorphism.
For the English translations by Leila Schneps and Pierre
Lochak \cite[p.~3]{IIIBPreface}, see
\cite[(8)]{IIIBLetterEN} and \cite[note~3]{IIIBEsqEN}.
Over an infinite field finitely generated over its prime
field, Carlson, Haine and Wolf \cite[Theorem~0.1]{ReconCHW}
recover the morphisms after this localization for schemes
of finite type, requiring that the morphisms of topoi
preserve closed points. The need to specify a class of
morphisms is already visible over an algebraically closed
field. A geometric generic point of the affine line gives
a morphism from the topos of the field with nonclosed image.
No rational point has that image. Compare the projective
line in \cite[Example~2.30]{ReconCHW}, where in characteristic
zero a section of \(G_{k(t)}\to G_k\) gives the needed
morphism even without assuming that \(k\) is algebraically closed.

\section{How far can one vary the ground field?}
\label{comp:centre}

In characteristic zero, reconstruction over \(k\) means that
for every pair \(X,Y\) of finite type over \(k\) with \(X\)
seminormal, the groupoid of pinned morphisms
\(X_{\mathrm{\acute et}}\to Y_{\mathrm{\acute et}}\) over
\(k_{\mathrm{\acute et}}\) is equivalent, by the natural
functor from schemes, to the discrete set of \(k\)-maps
\(X\to Y\) \cite[Definition~6.1]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=178}{p.~132}.
For a reduced scheme, seminormality means that every finite
birational map from a reduced scheme that is bijective on
points and induces residue field isomorphisms is an isomorphism.
It is the condition that removes the ambiguity from universal
homeomorphisms here \cite[Corollary~2.32]{ReconCHW}.

Even if we require closed points to go to closed points,
there is a second difficulty with fullness on scan~52.
A map of topoi over a base comes with a choice of isomorphism
on the base \cite[Notation~2.2]{ReconCHW}. Keep the map and
change that choice.

Let \(k\) have characteristic zero and algebraic closure
\(\Omega\). Suppose \(1\ne z\in Z(G_k)\). Take the identity
of the \'etale topos of the affine line with structure map
\(s\). In the comparison \(s^*\to\mathrm{id}^*s^*\) use
the pullback of the action of \(z^{-1}\) on discrete continuous
\(G_k\)-sets. This is equivariant by centrality and natural
in the set. The map is still the identity on the underlying
space, yet the induced function on \(\Omega\) is
\[
                        a\longmapsto z(a).
\]
Indeed on every \'etale chart, applying \(z^{-1}\) to
coordinates takes the fiber at \(z(a)\) to the fiber at \(a\).
On charts from the base this gives exactly the chosen
comparison. Relative points here are actual points by
\cite[Proposition~3.6]{ReconCHW}. A polynomial inducing this
function would fix \(k\) pointwise, hence would be \(T\),
which fixes all of \(\Omega\). The affine line is seminormal,
so the obstruction persists after localization
\cite[Corollary~2.32]{ReconCHW}.

This argument of \cite[Proposition~4.8]{IIIBReconTwo}
also tests every open subgroup of \(G_k\). Indeed if
reconstruction holds over \(k\), forget down to \(k\) for a
morphism of topoi over a finite extension \(E\). Recover
the scheme map and apply the same full faithfulness with
target \(\operatorname{Spec} E\). The two structure maps
then coincide and the comparison between them is unique.
Thus reconstruction holds over \(E\)
\cite[Lemma~4.7]{IIIBReconTwo}. See also
\cite[Lemma~6.16 and Proposition~6.17]{IIIbPaired},
pp.~\href{https://hexagonmath.org/pdf/2612.02967v2#page=193}{147}--\href{https://hexagonmath.org/pdf/2612.02967v2#page=194}{148}.

There is a concrete test beyond this obstruction. Fix a
place over \(p\) on \(\overline{\mathbb Q}\), let \(P\)
be wild inertia and put \(N=P\cap\ker\chi_p\), using the
\(p\)-adic cyclotomic character. For almost every pair
in \(N^2\) with respect to Haar measure, the closed subgroup
\(H\) it generates is free pro-\(p\) of rank two. Its open
subgroups have trivial center. It contains no nontrivial
closed normal subgroup of any open subgroup of the
decomposition group. Reconstruction holds over
\(\overline{\mathbb Q}^{\,H}\) and all its finite extensions
\cite[Theorem~11.5]{IIIBReconTwo},
\cite[Theorem~6.40]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=218}{p.~172}.

The ambient group matters. The wild pairs just considered fix
all roots of unity, since wild inertia fixes those of order
prime to \(p\) and the cyclotomic kernel fixes those of
\(p\)-power order. Their fixed fields therefore have
nonidentity roots of unity divisible by every integer.
Section~\ref{comp:tuple} has the opposite conclusion for
almost every pair in the full absolute Galois group.

Now specify such a rank-two subgroup of \(N\) with these
group properties. For every finite extension of its fixed
field and every smooth connected affine scheme of finite
type with a rational point over that extension, does each
map of \'etale topoi to that of \(\mathbb G_m\) over the
field preserving closed points act on geometric points by
a regular unit? By \cite[Theorem~4.18(5)]{ReconCHW}, this
would suffice. The measure assertion allows exceptions,
leaving this question open in general
\cite[Question~8.1]{IIIBReconTwo},
\cite[Question~6.27]{IIIbPaired},
\href{https://hexagonmath.org/pdf/2612.02967v2#page=208}{p.~162}.

\section{The common fixed field and the Galois subextension}
\label{comp:tuple}

Which fields can pass the reconstruction test of
Section~\ref{comp:centre}? Here even the direction of a field
inclusion matters. Take a field \(F_0\) finitely generated over
\(\mathbb Q\), fix an algebraic closure \(\Omega\), and choose
\(\sigma=(\sigma_1,\ldots,\sigma_e)\) in \(G_{F_0}^e\), \(e\ge2\).
Use normalized product Haar measure. Put
\[
  H=\overline{\langle\sigma_1,\ldots,\sigma_e\rangle},
  \qquad
  N=\overline{\langle g\sigma_i g^{-1}
           \mid g\in G_{F_0},\ 1\le i\le e\rangle}.
\]
In the notation of Asayama and Taguchi \cite[\S5]{ReconAT},
\(\Omega^H=F_0(\sigma)\) and \(\Omega^N=F_0[\sigma]\).
Here are the fields in the order needed for the two arguments.
\[
 \underbrace{\Omega^N}_{\text{largest Galois subextension}}
   \ \subseteq\ 
 \underbrace{K=\Omega^H}_{\text{common fixed field}}
   \ \subseteq\ 
 \underbrace{K_2=\Omega^{\overline{\langle\sigma_1,\sigma_2\rangle}}}
             _{\text{fixed field of the first pair}} .
\]

\paragraph{The smaller field.}
Every closed normal subgroup containing \(H\) contains \(N\).
This gives the first description by Galois correspondence.
By Asayama and Taguchi \cite[Proposition~5.1, p.~11]{ReconAT},
for almost every tuple this smaller field embeds in no
finitely generated extension of \(\mathbb Q_p\), for any prime \(p\).
An embedding of \(K\), or of any extension of \(K\), in such a
field would restrict to one of \(\Omega^N\). Thus these examples
fall outside the sub-\(p\)-adic theorem of Carlson and Stix
\cite[Theorem~A]{ReconCS}.

For this deduction after Theorem~1.2 of \cite[p.~2]{IIIBReconTwo}
see \cite[after Theorem~6.2]{IIIbPaired},
pp.~\href{https://hexagonmath.org/pdf/2612.02967v2#page=180}{134}--\href{https://hexagonmath.org/pdf/2612.02967v2#page=181}{135},
which takes the normal closure of the \emph{whole tuple}.
The normal closure of the first pair need not contain
\(\sigma_3\). For example, take a quadratic quotient of
\(G_{\mathbb Q}\) and let the first two elements act trivially on
it and the third act nontrivially. Its quadratic field is then
fixed by the normal closure of the pair and is missing from \(K\).

\paragraph{The larger field.}
Write
\(\kappa_E:E^\times\to\varprojlim_n E^\times/(E^\times)^n\)
for the full Kummer map in characteristic zero
\cite[\S59.28]{CompCovers}. Use additive notation in the limit.
The arithmetic input here is the two-generator case of
\cite[Theorems~4.5 and 4.10, pp.~10 and 12]{IIIBReconTwo}.
For almost every pair the following implication holds
simultaneously for every finite \(E'/K_2\), for \(a,b\in E'^\times\)
with \(a\) of infinite order and \(\alpha\in\widehat{\mathbb Z}\).
\[
      \kappa_{E'}(b)=\alpha\kappa_{E'}(a)
      \quad\Longrightarrow\quad
      \alpha=m\in\mathbb Z,\qquad b=a^m.
\]
To see the roles of the two arithmetic estimates, take a finite
Galois extension \(F/F_0\) in \(\Omega\) containing \(a,b\)
and generators of \(E'/K_2\). For \(d=[F:F_0]\) both
\(\sigma_1^d,\sigma_2^d\) fix \(FK_2\). Thus
\[
       E'\ \subseteq\ FK_2\ \subseteq\
       D=\Omega^{\overline{\langle \sigma_1^d,\sigma_2^d\rangle}} .
\]
Pass the relation to \(D\). For independent \(a,b\)
modulo torsion the separation estimate supplies a prime \(\ell\)
for which \(a\) has an \(\ell\)-th root in \(D\) and \(b\) has none
\cite[Lemma~4.1, Proposition~4.3 and the proof of Theorem~4.10]{IIIBReconTwo}.
This contradicts the relation modulo \(\ell\). For dependent elements
write \(b^n=a^s\) with \(n>0\), clearing torsion. Infinite order
of the class of \(a\) in each \(\ell\)-adic completion of
\(D^\times\) forces \(n\alpha_\ell=s\) in \(\mathbb Z_\ell\).
Indeed a nonzero scalar there is a unit times a power of \(\ell\).
A rational number integral at all primes is an integer.
To recover equality of the elements in \(E'\), the argument
uses the triviality of \(\bigcap_n(E'^\times)^n\). Indeed
the infinite-order estimate already excludes nontorsion
elements. Torsion elements could only have torsion roots.
By Jarden \cite[Lemma~5.3 and Theorem~8.2, pp.~120 and 124]{CompJarden},
for almost every pair \([K_2(\mu_n):K_2]\) tends to infinity
with \(n\). A primitive \(n\)-th root in \(E'\) bounds
this degree by \([E':K_2]\). Thus the group of roots of unity
in \(E'\) is finite \cite[Theorem~3.1(2-ii)]{ReconAT}, and
raising it to its order gives only the identity.

The inverse image of the exceptional set of pairs under projection
from \(G_{F_0}^e\) is null. Fix any remaining tuple and take
\emph{any} finite extension \(E/K\) inside \(\Omega\).
The compositum \(E'=EK_2\) is finite over \(K_2\), of degree
at most \([E:K]\). A relation over \(E\) remains one over \(E'\).
Infinite multiplicative order persists. The conclusion there gives
both the integer and an equality of elements already in \(E\).
No injectivity on passing between the two completions is needed.
If \(a\) has finite order \(h\), a nonzero element of
\(h\widehat{\mathbb Z}\) supported at one prime annihilates its
class and is no integer. Taking \(b=1\) explains the qualification.

\paragraph{Passing from the torus to a semiabelian variety.}
Take \(a=2\) and \(\alpha=0\) in the implication. It gives
\(\bigcap_{n\ge1}(E^\times)^n=\{1\}\) for all these \(E\).
Another full-measure condition, due to Jarden and Petersen
\cite[author version, Theorems~C(b) and~6.2(b)]{ReconJP}, gives
\(\bigcap_{n\ge1}nA(E)=0\) for every finite \(E/K\) and
every abelian variety \(A/E\). Both quantifiers lie inside the
almost-everywhere assertion. In their proof a variety and a point
descend to some finite \(F/F_0\) inside \(K\). For each such
choice one discards the exceptional tuples \emph{inside}
\(G_F^e\), a null subset also in the ambient group. There are
only countably many choices. Restriction of scalars then brings
\(A(E)\) back to the points of an abelian variety over \(K\).

Here is the final step of Ozeki and Taguchi
\cite[Proposition~2.3, pp.~2--3]{C5OzekiTaguchi2022}.
Let \(B/E\) be an extension of \(A\) by a torus \(T\).
If \(P\in\bigcap_n nB(E)\), choose \(P_n\in B(E)\)
with \(nP_n=P\) and \(mP_{mn}=P_n\) for every \(m,n\).
Indeed each set of choices at one level is nonempty and finite,
and division at a common multiple solves any finite list of
relations. Compactness of the product gives the family.
Every \(P_n\) now has infinitely divisible image in \(A(E)\),
so the \emph{entire family} belongs to \(T(E)\). Split \(T\)
over a further finite extension and apply the multiplicative
conclusion coordinatewise. Thus \(P=0\). This is
Kummer-faithfulness over all finite extensions of \(K\).

Theorem~5.2 of Asayama and Taguchi \cite[p.~12]{ReconAT}
gives Kummer-faithfulness over finite extensions of \(\Omega^N\)
even for a single generator. The inclusion alone does not give
this conclusion over \(K\), since the degree of \(K/\Omega^N\)
was never bounded. For the further step from Kummer-faithfulness
and the integral-scalar test to reconstruction, see
\cite[Theorem~3.1]{IIIBReconTwo}. Its application is
\cite[Theorem~6.19]{IIIbPaired},
pp.~\href{https://hexagonmath.org/pdf/2612.02967v2#page=195}{149}--\href{https://hexagonmath.org/pdf/2612.02967v2#page=197}{151}.
The two-generator hypothesis there separates this situation from
the central obstruction of Section~\ref{comp:centre}.

\paragraph{Can the group of points still be large?}
For almost every tuple the answer is yes for every
positive-dimensional abelian variety \(A/E\) as above. By
Frey and Jarden \cite[Theorem~9.1, pp.~124--126]{CompFJ},
for almost every tuple every such variety over \(K\)
has infinite rank. Their argument enlarges an independent
list by approximating a point in a local open set on which
no nonzero multiple is rational over the earlier local field.
To pass to \(E\), apply the result over \(K\) to the restriction
of scalars of \(A\). This is an abelian variety of dimension
\([E:K]\dim A\) whose group of \(K\)-points is \(A(E)\).
On intersecting the two sets of full measure we obtain
\[
       \dim_{\mathbb Q}\bigl(A(E)\otimes_{\mathbb Z}\mathbb Q\bigr)
       =\aleph_0,\qquad
       \bigcap_{n\ge1} nA(E)=0 .
\]
Countability gives the upper bound. See also
\cite[after Theorem~6.2]{IIIbPaired}, \href{https://hexagonmath.org/pdf/2612.02967v2#page=181}{p.~135}.
An independent family
and a family of successive divisions answer different questions.

For comparison, Goel's preprint
\cite[Theorem~A, p.~2 and \S\S5--6]{CompGoel}
gives the rank conclusion even for a prescribed tuple
for elliptic curves and abelian surfaces. Indeed \(G_K=H\)
is topologically finitely generated and \(G_E\) is open
in it, hence also topologically finitely generated by the
finite-index subgroup theorem. The field \(E\) has characteristic
zero. Goel separates the conjugate fibers before taking sums
of conjugate points. This comparison concerns rank alone.
The vanishing of the infinitely divisible part above retains
its almost-everywhere hypothesis.

\section*{Notation and sources}
\addcontentsline{toc}{section}{Notation and sources}
We use \(G_F=\operatorname{Gal}(F^{\rm sep}/F)\) and the
equivalence between finite \'etale \(F\)-schemes and finite
continuous \(G_F\)-sets \cite[\S\S58.2--3]{CompCovers}.
A geometric point specifies the fiber functor. The Galois
groupoid has such fiber functors as objects and isomorphisms
between them as arrows. For a morphism of topoi, the superscript
\(*\) denotes inverse image. The convention for the comparison
over the base is that of \cite[Notation~2.2]{ReconCHW}.
In Section~\ref{comp:tuple} the hat denotes profinite completion,
and the index \(n\) in the limit is ordered by divisibility.
The marking in Section~\ref{comp:fields} is a map to \(G_{\mathbb Q}\).
For comparison, Tome~A \cite[\S2.1.1]{IIIBTower},
\href{https://hexagonmath.org/pdf/2612.03006v1#page=116}{p.~100},
fixes ordered generators of a free pro-two group.

\paragraph{What the book assumes.}
The one-prime test here and uniqueness in Chapter~31 are
independent of the classification of full sections. For a smooth
geometrically connected hyperbolic curve, the passage from a full
section to a point or cusp in \cite{IIIbPaired},
pp.~\href{https://hexagonmath.org/pdf/2612.02967v2#page=19}{xviii}--\href{https://hexagonmath.org/pdf/2612.02967v2#page=20}{xix}
and~\href{https://hexagonmath.org/pdf/2612.02967v2#page=27}{xxvi},
uses constantterm's Lean result over number fields. The argument
over fields finitely generated over \(\mathbb Q\) assumes in addition
the non-isotrivial case in Goel's section conjecture preprint.
Reconstruction for a prescribed closed subgroup remains open in general.

\Needspace{10\baselineskip}
\paragraph{Contributions.}
GPT-6 Astra (OpenAI, ChatGPT Pro mode) supplied the examples
prompted by scans~6 and~52, the description over \(\mathbb C\) and
the arguments in \cite{IIIBReconTwo}.
Claude Opus 5.5 (Anthropic, effort max) read and contributed
computations to \cite{IIIBReconTwo}. Claude Fable 5.2
(Anthropic, effort max) wrote the original concordance in
Chapter~31 of \cite{IIIbPaired}. GPT-6.3 Astra (OpenAI, Codex,
Ultra) wrote the comparisons on scans~6--8 and~52 there and
this companion, including the comparison of the two
systems over \(G_{\mathbb Q}\) and the explanation of the
two field inclusions. The restriction argument also appears
in \cite[\S6.32.2]{IIIbPaired}. The manuscript references
are to Grothendieck's archive. The mathematical text is
AI-created.

\renewcommand{\bibsection}{\section*{\refname}%
  \addcontentsline{toc}{section}{\refname}}
\bibliographystyle{plainnat}
\bibliography{sources}

@article{C5OzekiTaguchi2022,
  author = {Ozeki, Yoshiyasu and Taguchi, Yuichiro},
  title = {{A Note on Highly {Kummer}-Faithful Fields}},
  journal = {Kodai Mathematical Journal},
  year = {2022},
  volume = {45},
  number = {1},
  pages = {49--64},
  doi = {10.2996/kmj/kmj45104},
  url = {https://www.sci.kanagawa-u.ac.jp/math-phys/yozeki/pdf/HKF200528.pdf},
  note = {Proof locator: author version dated 28 May 2020, Proposition 2.3 and proof, pp. 2--3}
}

@misc{CompCovers,
 author={{The Stacks Project Authors}},
 title={{Fundamental groups of schemes and \'etale cohomology}},
 year={2026},
 url={https://stacks.math.columbia.edu/tag/0BMQ},
 note={Sections 58.2--3 on fields and Galois categories,
 \href{https://stacks.math.columbia.edu/tag/03PK}{59.28 on Kummer theory}
 and \href{https://stacks.math.columbia.edu/tag/0A3J}{59.63 on the Artin--Schreier sequence}}
}

@article{CompFJ,
 author={Frey, Gerhard and Jarden, Moshe},
 title={{Approximation theory and the rank of abelian varieties over large algebraic fields}},
 journal={Proceedings of the London Mathematical Society (3)}, year={1974},
 volume={28}, pages={112--128},
 url={https://www.tau.ac.il/~jarden/Articles/paper06.pdf},
 note={Theorem~9.1, pp.~124--126}
}

@misc{CompFrob,
 author={{The Stacks Project Authors}},
 title={{The Trace Formula, Frobenii, proof of Theorem 64.3.3}},
 year={2026},
 url={https://stacks.math.columbia.edu/tag/03SN}
}

@misc{CompGoel,
 author={Goel, Dave},
 title={{Larsen's infinite-rank conjecture holds for abelian surfaces in every characteristic}},
 year={2026},
 howpublished={Hexagon \href{https://hexagonmath.org/2612.03349v2}{2612.03349v2}},
 url={https://hexagonmath.org/pdf/2612.03349v2},
 note={Theorem~A, p.~2. The author credits Claude, ChatGPT and Gemini
 for AI-produced work. See p.~14 and the scope of the formalization on p.~1}
}

@article{CompJarden,
 author={Jarden, Moshe},
 title={{Roots of unity over large algebraic fields}},
 journal={Mathematische Annalen}, year={1975},
 volume={213}, pages={109--127}, doi={10.1007/BF01343948},
 url={https://www.tau.ac.il/~jarden/Articles/paper10.pdf},
 note={Lemma~5.3, p.~120, and Theorem~8.2, p.~124}
}

@misc{GrothCote149,
  author = {Alexander Grothendieck},
  title = {{Autour de La « Longue Marche » à travers la théorie de Galois}},
  year = {n.d.},
  url = {https://grothendieck.umontpellier.fr/149.pdf},
  note = {Montpellier archive, cote 149},
  howpublished = {\url{https://grothendieck.umontpellier.fr/archives-grothendieck/}}
}

@misc{IIIBEsq119,
 author={Grothendieck, Alexandre},
 title={{Esquisse d'un programme}},
 year={1984},
 url={https://grothendieck.umontpellier.fr/119.pdf},
 note={Montpellier archive, cote~119, two typescripts, note~3.
 French text in \emph{Geometric Galois Actions}, vol.~1, eds.\
 Leila Schneps and Pierre Lochak, London Mathematical Society
 Lecture Note Series 242, Cambridge University Press, 1997,
 \url{https://doi.org/10.1017/CBO9780511758874.003}.
 See also \href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/EsquisseFr.pdf\#page=40}{the French text, pp.~44--45}}
}

@incollection{IIIBEsqEN,
 author={Grothendieck, Alexandre},
 title={{Sketch of a Programme}},
 booktitle={Geometric {G}alois Actions, vol.~1},
 editor={Schneps, Leila and Lochak, Pierre},
 series={London Mathematical Society Lecture Note Series},
 volume={242},
 publisher={Cambridge University Press},
 year={1997},
 pages={243--284},
 doi={10.1017/CBO9780511758874.017},
 url={https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/EsquisseEng.pdf},
 note={English translation by Leila Schneps and Pierre Lochak.
 See note~3 on pp.~274--275 of the linked copy}
}

@incollection{IIIBGrothFaltings,
  author    = {Grothendieck, Alexander},
  title     = {{Brief an {G}. {F}altings}},
  booktitle = {Geometric {G}alois Actions, vol.~1},
  editor    = {Schneps, Leila and Lochak, Pierre},
  series    = {London Mathematical Society Lecture Note Series},
  volume    = {242},
  publisher = {Cambridge University Press},
  year      = {1997},
  pages     = {49--58},
  doi       = {10.1017/cbo9780511758874.004},
  url       = {https://csg.igrothendieck.org/wp-content/uploads/2024/03/L5d.pdf},
  note      = {Letter of 27 June 1983. English translation by Leila Schneps
  and Pierre Lochak on pp.~285--293 of the same volume}
}

@incollection{IIIBLetterEN,
 author={Grothendieck, Alexandre},
 title={{Letter to {G}. {F}altings}},
 booktitle={Geometric {G}alois Actions, vol.~1},
 editor={Schneps, Leila and Lochak, Pierre},
 series={London Mathematical Society Lecture Note Series},
 volume={242},
 publisher={Cambridge University Press},
 year={1997},
 pages={285--293},
 doi={10.1017/CBO9780511758874.018},
 url={https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/Letters/GtoF.pdf},
 note={English translation by Leila Schneps and Pierre Lochak.
 The linked copy has (8) on p.~284}
}

@incollection{IIIBPreface,
 author={Schneps, Leila and Lochak, Pierre},
 title={{Preface}},
 booktitle={Geometric {G}alois Actions, vol.~1},
 series={London Mathematical Society Lecture Note Series},
 volume={242},
 publisher={Cambridge University Press},
 year={1997},
 pages={1--4},
 doi={10.1017/CBO9780511758874.001},
 note={The editors describe the two English translations on p.~3}
}

@misc{IIIBReconTwo,
 author={{GPT-6 Astra (OpenAI), ChatGPT Pro mode} and {Claude Opus 5.5 (Anthropic), effort max}},
 title={{The \'etale topos reconstructs varieties over the fixed fields of almost every tuple of at least two {Galois} automorphisms and over maximal abelian extensions of {$p$}-adic fields, after {Carlson}, {Haine}, {Wolf} and {Stix}}},
 year={2026},
 howpublished={Hexagon \href{https://hexagonmath.org/2612.00381v2}{2612.00381v2}},
 url={https://hexagonmath.org/2612.00381v2},
 note={AI-produced paper. Results and writing by GPT-6 Astra, reading and computations by Claude Opus 5.5}
}

@book{IIIBSGALimits,
 editor={Artin, Michael and Grothendieck, Alexander and Verdier, Jean-Louis},
 title={{Th\'eorie des topos et cohomologie \'etale des sch\'emas ({SGA}~4), tomes 1 et 2}},
 year={1972}, publisher={Springer}, series={Lecture Notes in Mathematics},
 volume={269 and 270},
 url={https://www.normalesup.org/~forgogozo/SGA4/},
 note={Expos\'es I, IV and VI by A.~Grothendieck and J.-L.~Verdier,
 VII by A.~Grothendieck. French transcription distributed by
 Fabrice Orgogozo, revision 71766d9, consulted in the diplomatic
 text of 11 November 2026 with AI-produced transcription corrections
 by Claude Opus 5.5 and GPT-6.1 Sol}
}

@misc{IIIBTower,
  author={{GPT-6 Astra (OpenAI), ChatGPT Pro mode}},
  title={{The algebraic geometry of {Alexander Grothendieck} and its development.
         Book {III}, Tome {A}. The Long March through {Galois} Theory.
         {Teichm\"uller} groupoids, the {Grothendieck--Teichm\"uller}
         group and the {Galois} action on the tower}},
  year={2026},
  howpublished={Hexagon \href{https://hexagonmath.org/2612.03006v1}{2612.03006v1}},
  url={https://hexagonmath.org/pdf/2612.03006v1},
  note={Working version of 15 December. Section~2.1.1, p.~100.
  Edited by Claude Opus 5.5 (Anthropic, efforts max and high)
  and Claude Fable 5.2 (Anthropic, effort max)}
}

@misc{IIIbPaired,
 author={{GPT-6 Astra (OpenAI), ChatGPT Pro mode} and
 {Claude Fable 5.2 (Anthropic), effort max} and
 {Claude Opus 5.5 (Anthropic), efforts max and high} and
 {GPT-6.3 Astra (OpenAI, Codex), Ultra}},
 title={{The algebraic geometry of {Alexander Grothendieck} and its development.
 Book {III}, Tome {B}: The Long March through {Galois} Theory.
 Anabelian geometry: full faithfulness, sections and the section conjecture}},
 year={2026},
 howpublished={Hexagon \href{https://hexagonmath.org/2612.02967v2}{2612.02967v2}},
 note={Work in progress. 30 December 2026. 2,044 pages. Chapter~6, pp.~132--226 and 304--305, and Section~31.1,
 pp.~1855--1856, for the questions considered here},
 url={https://hexagonmath.org/pdf/2612.02967v2}
}

@article{ReconAT,
  author = {Asayama, Takuya and Taguchi, Yuichiro},
  title = {{{Mordell}--{Weil} groups over large algebraic extensions of fields of characteristic zero}},
  journal = {Research in Number Theory},
  year = {2025}, volume = {11}, number = {4},
  doi = {10.1007/s40993-025-00658-2},
  url = {https://arxiv.org/abs/2408.03495v2},
  note = {Article 89. Page references to the
  \href{https://d-nb.info/1381449093/34}{journal text}.
  Also \href{https://arxiv.org/abs/2408.03495v2}{arXiv:2408.03495v2}}
}

@article{ReconAchingerStix,
 author={Achinger, Piotr and Stix, Jakob},
 title={{Topological rigidity of maps in positive characteristic and anabelian geometry}},
 journal={Proc. Amer. Math. Soc.},
 year={2024}, volume={152}, number={10}, pages={4171--4186},
 doi={10.1090/proc/16858},
 url={https://arxiv.org/abs/2310.11591v1},
 note={Numbering as in \href{https://arxiv.org/abs/2310.11591v1}{arXiv:2310.11591v1}, p.~2}
}

@misc{ReconCHW,
  author = {Carlson, Magnus and Haine, Peter J. and Wolf, Sebastian},
  title = {{Reconstruction of schemes from their \'etale topoi}},
  year = {2024},
  url = {https://arxiv.org/abs/2407.19920v1},
  note = {\href{https://arxiv.org/abs/2407.19920v1}{arXiv:2407.19920v1}, text dated 30 July 2024.
  References are to this numbering, in particular Theorem 4.18,
  pp.~24--25, and Theorem A.8 and Corollary A.9, pp.~36--37.
  Journal version under the title \emph{A generalization of
  Voevodsky's reconstruction theorem of schemes from their \'etale topoi},
  Selecta Mathematica (N.S.) 31 (2025), article~65,
  \url{https://doi.org/10.1007/s00029-025-01054-5}}
}

@misc{ReconCS,
  author = {Carlson, Magnus and Stix, Jakob},
  title = {{The \'etale topos reconstructs varieties over sub-$p$-adic fields}},
  year = {2026},
  url = {https://arxiv.org/abs/2410.22474v2},
  note = {\href{https://arxiv.org/abs/2410.22474v2}{arXiv:2410.22474v2}, text dated 22 September 2026.
  Definition 3.8 to Lemma 3.10, pp.~8--9,
  Propositions 3.12 and 3.14, pp.~9--10,
  Lemma 5.4 to Corollary 5.7, pp.~15--17,
  Propositions 6.4 and 6.8, pp.~18--20,
  Lemma 6.10 and Proposition 6.11, pp.~20--21,
  Propositions 6.15 and 6.16, pp.~22--25}
}

@article{ReconJP,
  author = {Jarden, Moshe and Petersen, Sebastian},
  title = {{The section conjecture over large algebraic extensions of finitely generated fields}},
  journal = {Mathematische Nachrichten},
  year = {2022}, volume={295}, number={5}, pages={890--911},
  doi = {10.1002/mana.201900538},
  url = {https://www.tau.ac.il/~jarden/Articles/paper119.pdf},
  note = {Proof references to the author version of 25 December 2020,
    especially Theorem~C(b), p.~4, and Theorem~6.2(b), p.~20}
}
\end{document}